\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=30mm,top=28mm,bottom=28mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
 pdftitle={A weighted proof of Andr\'asfai's Ramsey--Tur\'an conjecture},
 pdfauthor={Qi Wu and Yong Lu},
 pdfkeywords={Ramsey-Turan theory, triangle-free graphs, independence number, Andrasfai graphs}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\Andrasfai}{Andr\'asfai}
\newcommand{\RT}{Ramsey--Tur\'an}
\newcommand{\LPR}{\L uczak, Polcyn and Reiher}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathcal N}
\newcommand{\PP}{\mathcal P}
\newcommand{\pos}[1]{(#1)_+}
\DeclareMathOperator{\ex}{ex}

\title{\bfseries A weighted proof of \Andrasfai's\\[3pt]
\RT\ conjecture}
\author{Qi Wu,\quad Yong Lu\thanks{Corresponding author.}\\[3pt]
\small School of Mathematics and Statistics, Jiangsu Normal University,\\[-1pt]
\small Xuzhou, Jiangsu 221116, China\\[-1pt]
\small Email addresses:~\texttt{wuqimath@163.com} (Q. Wu), \texttt{luyong@jsnu.edu.cn} (Y. Lu)}
\date{}

\makeatletter
\renewcommand{\@maketitle}{
  \begin{center}
    {\LARGE \@title\par}
    \vskip 1.1em
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}
}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
\noindent
Let $n$ and $s$ be positive integers with $n/3<s\le n/2$.
Denote by $\ex(n,s)$ the maximum number of edges of a triangle-free
graph of order $n$ with independence number at most $s$.
In 1962, \Andrasfai\ conjectured that $\ex(n,s)$ is attained by a
blow-up of an \Andrasfai\ graph. In this paper, we give a weighted proof of this
conjecture by removing the minimum degree condition in a theorem of
\LPR. More precisely, we prove that $2\ex(n,s)=ns-r(d-r)$, where
$d=3s-n$ and $r$ is the remainder when $s$ is divided by $d$.
\end{abstract}

\noindent{\small\textit{Keywords.} \RT\ theory, triangle-free graphs,
independence number, \Andrasfai\ graphs.}

\section{Introduction}\label{sec:intro}

All graphs considered in this paper are finite and simple.
Let $G$ be a graph with vertex set $V(G)$ and edge set $E(G)$.
For $v\in V(G)$, let $N_G(v)$ be the set of vertices adjacent to
$v$ in $G$ and let $\deg_G(v)=|N_G(v)|$. Denote by $e(G)$,
$\delta(G)$ and $\alpha(G)$ the number of edges, the minimum degree
and the independence number of $G$, respectively.

For two positive integers $n$ and $s$, let
$$
 \ex(n,s)=\max\{e(G): |V(G)|=n,\ K_3\nsubseteq G,\ \alpha(G)\le s\},
$$
provided that there is such a graph $G$. For a survey on \RT\
theory, we refer the reader to Simonovits and S\'os~\cite{survey}.
Liu, Reiher, Sharifzadeh and Staden~\cite{geometric} used geometric
constructions to obtain lower bounds for generalized \RT\ densities.
Lesgourgues, Liebenau and Taylor~\cite{purple} considered colorings
of the edges of a complete graph in which each edge is red, blue or both.
They studied the maximum number of edges receiving both colors when
red and blue cliques of prescribed orders are forbidden.

If $s\ge n/2$, then $\ex(n,s)=\lfloor n^2/4\rfloor$ by Mantel's
theorem~\cite{Mantel}, as the independence number of the balanced
complete bipartite graph of order $n$ is $\lceil n/2\rceil$.
If $G$ is triangle-free, then $N_G(v)$ is an independent set of
$G$ for each $v\in V(G)$. So $2e(G)\le |V(G)|\alpha(G)$ and hence
$2\ex(n,s)\le ns$. For any fixed $0<\gamma\le 1/3$, it follows
from the constructions of Brandt~\cite{Brandt} that
$2\ex(n,\lfloor\gamma n\rfloor)=\gamma n^2+o(n^2)$ as $n\to\infty$
(see also~\cite[Section~1.2]{density}). In the following, we
consider the case $n/3<s\le n/2$.

A \emph{blow-up} of a graph $G$ is obtained from $G$ by replacing
each vertex $v$ by an independent set $V_v$, possibly empty, and
joining each vertex of $V_u$ to each vertex of $V_v$ for every
$uv\in E(G)$. The sets $V_v$ are pairwise disjoint and are called
the vertex classes of the blow-up.
For a positive integer $j$, the \emph{\Andrasfai\ graph} $\Gamma_j$
is the graph with vertex set $\mathbb Z/(3j-1)\mathbb Z$ in which
two vertices $x$ and $y$ are adjacent if and only if
$x-y\in\{j,j+1,\ldots,2j-1\}$. In particular, $\Gamma_1=K_2$ and
$\Gamma_2\cong C_5$.

In 1962, \Andrasfai~\cite{And} proved that
$\ex(n,s)=n^2-4ns+5s^2$ for $2n/5\le s\le n/2$ and that this
maximum is attained by a blow-up of $C_5$
(see also~\cite[Theorem~1.1]{density}). He conjectured that
for each $s$ with $n/3<s\le n/2$, there is a blow-up of some
$\Gamma_j$ of order $n$ with independence number at most $s$ and
$\ex(n,s)$ edges.

For each integer $j\ge 1$ and all real numbers $n$ and $s$, let
\begin{equation}\label{eq:g}
 g_j(n,s)=\frac{j(j-1)}{2}n^2-j(3j-4)ns
          +\frac{(3j-4)(3j-1)}{2}s^2.
\end{equation}
\LPR~\cite[Conjecture~1.1]{vega} slightly revised the conjecture as follows.

\begin{conjecture}[\Andrasfai]\label{conj:and}
Let $n$ and $s$ be positive integers with $n/3<s\le n/2$.
Then $\ex(n,s)=\min_{j\in\mathbb Z_{\ge 1}}g_j(n,s)$.
\end{conjecture}

We recall how to determine the minimum in
Conjecture~\ref{conj:and} (see also~\cite[Corollary~2.7]{density}).
Let $n$ and $s$ be as in Conjecture~\ref{conj:and} and let $d=3s-n$.
Then $0<d\le s$. By \eqref{eq:g}, $g_{j+1}(n,s)-g_j(n,s)=d(jd-s)$
for each integer $j\ge 1$. Thus, for each positive integer $k$,
$g_k(n,s)$ attains the minimum in Conjecture~\ref{conj:and} if and
only if $(k-1)d\le s\le kd$. Note that $g_k(n,s)=g_{k+1}(n,s)$
when $s=kd$. Since $g_1(n,s)$ attains the minimum only when
$s=d$, we may take $k\ge 2$. In this case,
$(k-1)d\le s\le kd$ if and only if
$\frac{k}{3k-1}n\le s\le\frac{k-1}{3k-4}n$.

The case $k=2$ is the result of \Andrasfai\ stated above.
\LPR\ proved Conjecture~\ref{conj:and} for $k=3$
in~\cite[Theorem~1.2]{density} and for $k=4$
in~\cite[Theorem~1.2]{next}. Thus the conjecture holds for
$4n/11\le s\le n/2$. They also proved in~\cite[Theorem~1.2]{vega}
that, for each integer $k\ge 2$, $\ex(n,s)=g_k(n,s)$ whenever
$0\le s/n-k/(3k-1)\le 1/(600k^6)$.

In \cite{strong}, \LPR\
stated that they planned to prove Conjecture~\ref{conj:and} in a
subsequent paper using their structure theorem for maximal
triangle-free graphs.
To date, we have not found a publicly available paper by these
authors giving the proof in full.

The first assertion of the following theorem is the equivalent
form of Conjecture~\ref{conj:and} given in~\cite[Conjecture~1.1]{next}.
The construction for the lower bound is due to
\LPR~\cite[Fact~1.5]{density}. We give a weighted proof of the
upper bound.

\begin{theorem}\label{thm:main}
Let $k\ge 2$ be an integer. If $n$ and $s$ are positive integers
such that $\frac{k}{3k-1}n\le s\le\frac{k-1}{3k-4}n$, then
$\ex(n,s)=g_k(n,s)$. Moreover, there is a blow-up of $\Gamma_k$ of
order $n$ with independence number at most $s$ and $g_k(n,s)$ edges.
\end{theorem}

For a conjecture on the structure of all extremal graphs,
see~\cite[Conjecture~5.4]{vega}.

For the rest of this paper, we fix an integer $k\ge 2$.
For real numbers $n$ and $s$, let
\begin{equation}\label{eq:parameters}
 d=3s-n,\qquad a=kd-s,\qquad b=s-(k-1)d.
\end{equation}
Then $a+b=d$. As in the proof of~\cite[Fact~2.6]{density},
we rewrite \eqref{eq:g} as
\begin{equation}\label{eq:factor}
 ns-2g_k(n,s)=ab
 =\bigl((3k-1)s-kn\bigr)\bigl((k-1)n-(3k-4)s\bigr).
\end{equation}
For $n>0$, we have $a,b\ge 0$ if and only if
$\frac{k}{3k-1}n\le s\le\frac{k-1}{3k-4}n$. If $s$ lies outside
this interval, then $ab<0$ and $2g_k(n,s)>ns$.

Let $n$ and $s$ be as in Theorem~\ref{thm:main}. If $r$ is the
remainder when $s$ is divided by $d$, then $r=b$ for $b<d$ and
$r=0$ for $b=d$. Thus $ab=r(d-r)$, and by \eqref{eq:factor}
the equality in Theorem~\ref{thm:main} can be written as
$2\ex(n,s)=ns-r(d-r)$. The upper bound in Theorem~\ref{thm:main}
is equivalent to
$$
 \sum_{v\in V(G)}\bigl(s-\deg_G(v)\bigr)=ns-2e(G)\ge ab
$$
for every triangle-free graph $G$ of order $n$ with $\alpha(G)\le s$.

We first verify the lower bound. In the construction
of~\cite[Fact~1.5]{density}, we translate the vertex labels by
$k-1$ modulo $3k-1$, so that $1,k,2k$ become $k,2k-1,0$,
respectively.

Let $G$ be the blow-up of $\Gamma_k$ with $|V_0|=|V_k|=|V_{2k-1}|=b$
and $|V_i|=d$ for all other $i$. If $s=(k-1)n/(3k-4)$, then
$b=0$ and the three classes $V_0,V_k,V_{2k-1}$ are empty.
In all cases, $|V(G)|=3b+(3k-4)d=n$.
The neighborhood of each vertex of $\Gamma_k$ consists of $k$
consecutive vertices in the cyclic order and is independent.
Thus $\Gamma_k$ and $G$ are triangle-free.
In the cyclic order, the distances from $0$ to $k$, from $k$ to
$2k-1$ and from $2k-1$ to $0$ are $k$, $k-1$ and $k$, respectively.
So any $k$ consecutive vertices contain at least one of $0,k,2k-1$.
The only set of $k$ consecutive vertices containing two of them is
$\{k,k+1,\ldots,2k-1\}=N_{\Gamma_k}(0)$. The vertices $i$
for which $V_i$ meets a given independent set of $G$ form an
independent set of $\Gamma_k$. By~\cite[Fact~3.1(iii)]{vega}, these indices
are contained in the neighborhood of some vertex of $\Gamma_k$.
Since $b\le d$, we have
$\alpha(G)\le (k-1)d+b=s$.

Each vertex of $V_0$ has degree $(k-2)d+2b=s-a$ and each vertex
of $G$ outside $V_0$ has degree $s$. Since $d>0$, there is a vertex
of degree $s$ outside $V_0$ even if $b=0$. Its neighborhood is
an independent set of $G$. Thus $\alpha(G)=s$ and
$2e(G)=ns-ab=2g_k(n,s)$ by \eqref{eq:factor}. In particular, if
$s=kn/(3k-1)$, then all the classes have size $d$ and
$2\ex(n,s)=ns$.

It remains to prove that $\ex(n,s)\le g_k(n,s)$.
By the theorem of Brandt and Thomass\'e~\cite[Corollary~4.1]{BT}
as stated in~\cite[Theorem~5.1]{vega}, every maximal triangle-free
graph of order $N$ with minimum degree greater than $N/3$ is a
blow-up of an \Andrasfai\ graph or a Vega graph, with all vertex
classes nonempty. For the definition of Vega graphs,
see~\cite[Section~4.1]{vega}. Using this theorem, \LPR\ proved
the following result.

\begin{theorem}[\LPR~{\cite[Theorem~1.3]{vega}}]\label{thm:degree}
Let $k,N$ and $S$ be integers with $k\ge 2$ and $N\ge S\ge 1$.
If $H$ is a triangle-free graph of order $N$ with $\alpha(H)\le S$
and $\delta(H)>(k+1)N/(3k+2)$, then $e(H)\le g_k(N,S)$.
\end{theorem}

To remove the minimum degree condition in Theorem~\ref{thm:degree},
we consider a triangle-free graph $G$ with nonnegative vertex
weights. The weight of an edge is the product of the weights of
its ends. Let $n$ and $e$ be the total vertex weight and the total
edge weight, respectively, and let $s$ be an upper bound on the
weight of every independent set of $G$. If Theorem~\ref{thm:main}
does not hold, then the supremum $M$ of $(2e-2g_k(n,s))/(3s-n)^2$ over all
such choices with $3s>n$ is positive. In Section~\ref{sec:excess},
we show that we may choose $G$ with all vertex weights equal,
$3s-n=1$ and the above quotient arbitrarily close to $M$.
By deleting vertices of small degree and applying
Theorem~\ref{thm:degree} to the remaining graph, we obtain a
positive lower bound on $ns-2e$ depending only on $k$ and $M$.

For a triangle-free graph $H$ with $\alpha(H)\le S$, where $S$ is
a positive integer, \LPR~\cite[Definition~2.1]{next} defined the
\emph{fortress} of $H$ to be the graph whose vertices are the
independent sets of cardinality $S$ in $H$, two of which are adjacent
if and only if they are disjoint. In the proof of~\cite[Lemma~3.4]{next},
they added three vertices with prescribed independent sets as
their neighborhoods in $H$ and joined two of the new vertices
whose neighborhoods in $H$ were disjoint.

We use a similar construction for the family $\HH$ of all
independent sets of $G$ of weight at least $s-\eps$, where $\eps>0$
is sufficiently small. In Section~\ref{sec:variation}, we first
add a vertex $u_I$ with neighborhood $I$ for each $I\in\HH$,
leaving all the new vertices pairwise nonadjacent. By varying the
vertex weights and applying von Neumann's minimax theorem, we
assign weights to the members of $\HH$. We then use a matching
in $G-Z$ to bound the total weight assigned to the members of
$\HH$ disjoint from an independent set $Z$ of weight at least
$s-1/2$.

In Section~\ref{sec:finish}, we again add a vertex $u_I$ to $G$
for each $I\in\HH$ and join it to all the vertices of $I$.
This time we also join $u_I$ and $u_J$ whenever $I$ and $J$
are disjoint. By counting the edges joining pairs of new vertices
and using the lower bound on $ns-2e$, we obtain a quotient greater
than $M$, a contradiction.

\section{The normalized excess}\label{sec:excess}

Suppose to the contrary that the upper bound in Theorem~\ref{thm:main}
does not hold for the fixed integer $k$. Let $G$ be a triangle-free
graph with nonnegative vertex weights $w=(w_v)_{v\in V(G)}$.
Assign weight $w_uw_v$ to each edge $uv$ of $G$.

For a vector $p=(p_i)_{i\in A}$ indexed by a finite set $A$,
we write $p(B)=\sum_{i\in B}p_i$ for $B\subseteq A$.
In particular, for $X\subseteq V(G)$, we have $w(X)=\sum_{v\in X}w_v$.
Denote by $\alpha_w(G)$ the maximum weight of an independent set of
$G$. Let
$$
 n=w(V(G)),\qquad d_v=w(N_G(v))\quad(v\in V(G)),\qquad
 e=\sum_{uv\in E(G)}w_uw_v.
$$
We say that $(G,w,s)$ is \emph{admissible} if $s$ is a real number
such that $s\ge\alpha_w(G)$ and $d=3s-n>0$. Let $a$ and $b$ be as
in \eqref{eq:parameters}. Since $N_G(v)$ is independent, $d_v\le s$
for each $v\in V(G)$. Denote by $D$ the sum of the weighted degree
deficits. Then
\begin{equation}\label{eq:deficit}
 D=ns-2e=\sum_{v\in V(G)}w_v(s-d_v)\ge 0.
\end{equation}

By \eqref{eq:factor}, $2e-2g_k(n,s)=ab-D$. We call $(ab-D)/d^2$
the \emph{normalized excess} of $(G,w,s)$. Note that the normalized
excess remains unchanged if we multiply $s$ and the weight of each
vertex of $G$ by the same positive number. Let
\begin{equation}\label{eq:M}
 M=\sup_{(G,w,s)}\frac{2e-2g_k(n,s)}{d^2}
  =\sup_{(G,w,s)}\frac{ab-D}{d^2},
\end{equation}
where the supremum is taken over all admissible triples $(G,w,s)$.
By assigning weight one to each vertex of a counterexample to
Theorem~\ref{thm:main}, we have $M>0$. On the other hand,
$4ab\le(a+b)^2=d^2$. So $0<M\le 1/4$.

For convenience, let
\begin{equation}\label{eq:potential}
 Q(n,s)=-ns+ab-Md^2,\qquad \PP(G,w,s)=2e+Q(n,s).
\end{equation}
We regard $Q$ as a quadratic form on $\mathbb R^2$.
Since $Q(n,s)=-2g_k(n,s)-M(3s-n)^2$, it follows from \eqref{eq:M}
that $\PP(G,w,s)\le 0$ for every admissible triple $(G,w,s)$.

\begin{lemma}\label{lem:base}
Let $\eps>0$ with $\eps^4<M$. Then there is an admissible triple
$(G,w,s)$ with $w_v=c>0$ for each $v\in V(G)$ such that
\begin{equation}\label{eq:base}
 d=1,\qquad s=\alpha_w(G)=c\alpha(G),\qquad
 -\eps^4\le\PP(G,w,s)\le 0.
\end{equation}
Moreover, $a+b=1$, $0<a,b<1$, $k-1<s<k$ and $n<3k$.
\end{lemma}

\begin{proof}
By \eqref{eq:M}, there is an admissible triple $(H,x,S)$ such that
$$
 \frac{2E-2g_k(N,S)}{(3S-N)^2}>M-\eps^4>0,
$$
where $N=x(V(H))$ and $E=\sum_{uv\in E(H)}x_ux_v$.
For each positive integer $m$, let $G_m$ be the blow-up of $H$
obtained by replacing each vertex $v$ by an independent set $V_v$ of
cardinality $\lfloor mx_v\rfloor$. Let $N_m=|V(G_m)|$ and
$S_m=\lceil mS\rceil$. Then $G_m$ is triangle-free. Let $I$ be
an independent set of $G_m$ and let
$J=\{v\in V(H):V_v\cap I\ne\varnothing\}$. Since $J$ is independent
in $H$, we have
$$
 |I|\le\sum_{v\in J}\lfloor mx_v\rfloor\le mx(J)\le mS\le S_m.
$$
So $\alpha(G_m)\le S_m$. Note that $N_m/m\to N$, $S_m/m\to S$ and
$$
 \frac{e(G_m)}{m^2}=\sum_{uv\in E(H)}
 \frac{\lfloor mx_u\rfloor}{m}\frac{\lfloor mx_v\rfloor}{m}
 \longrightarrow E
$$
as $m\to\infty$. Since $3S-N>0$ and $g_k$ is homogeneous of degree
two, it follows that
$$
 \frac{2e(G_m)-2g_k(N_m,S_m)}{(3S_m-N_m)^2}
 \longrightarrow \frac{2E-2g_k(N,S)}{(3S-N)^2}.
$$
Choose $m$ sufficiently large that $3S_m>N_m$ and
$$
 \frac{2e(G_m)-2g_k(N_m,S_m)}{(3S_m-N_m)^2}>M-\eps^4>0.
$$
Since $2g_k(N_m,S_m)<2e(G_m)\le N_mS_m$, by \eqref{eq:factor},
$$
 \bigl((3k-1)S_m-kN_m\bigr)\bigl((k-1)N_m-(3k-4)S_m\bigr)>0.
$$
The two factors have sum $3S_m-N_m>0$. Hence both are positive and
$\frac{k}{3k-1}N_m<S_m<\frac{k-1}{3k-4}N_m\le N_m/2$.

Let $G$ be a triangle-free graph of order $N_m$ with
$\alpha(G)\le S_m$ and $e(G)=\ex(N_m,S_m)$. Such a graph exists
since $\alpha(G_m)\le S_m$ and $G_m$ is triangle-free. As
$N_m>2S_m$, by a lemma of \LPR~\cite[Lemma~2.8]{density}, $G$
contains two disjoint independent sets of size $S_m$. In particular,
$\alpha(G)=S_m$.

Assign weight $c=1/(3S_m-N_m)$ to each vertex of $G$ and let
$s=cS_m$. Then $s=\alpha_w(G)$, $n=cN_m$, $e=c^2e(G)$ and
$3s-n=1$. Thus $(G,w,s)$ is admissible. Since $e(G)\ge e(G_m)$,
by the homogeneity of $g_k$ and \eqref{eq:M}, we have
$$
 M-\eps^4<\frac{2e(G_m)-2g_k(N_m,S_m)}{(3S_m-N_m)^2}
 \le 2e-2g_k(n,s)\le M,
$$
which gives \eqref{eq:base}. By \eqref{eq:factor} and
\eqref{eq:deficit}, $ab\ge 2e-2g_k(n,s)>0$. Since $a+b=1$,
$a=k-s$ and $b=s-(k-1)$, we have $0<a,b<1$, $k-1<s<k$ and
$n=3s-1<3k$.
\end{proof}

Fix $0<\eps<M^2/(34272k^5)$. Since $k\ge 2$ and $0<M\le 1/4$,
we have $\eps<1/(27k^4)<1/(12k)$ and
$\eps^4<\eps<M/(2(1+17k^2))$. Now take $(G,w,s)$ as in
Lemma~\ref{lem:base}. Both $G$ and $c$ may depend on $\eps$.

To prove the following lemma, we adapt the vertex deletion
argument of \LPR\ in the proof of~\cite[Theorem~1.2]{vega}.

\begin{lemma}\label{lem:gap}
We have $ab-M\ge M/(34k^2)$.
\end{lemma}

\begin{proof}
Let $E=2e-2g_k(n,s)=ab-D$. Since $d=1$, by \eqref{eq:base},
$M-\eps^4\le E\le M$ and $ab-M=D+E-M\ge D-\eps^4$.
We show that $E\le 17k^2D$.

Let $\eta=1/(8k)$, $X=\{v\in V(G):d_v<s-\eta\}$ and $x=w(X)$.
For each $v\in X$, we have $s-d_v>\eta$. By \eqref{eq:deficit},
$D\ge\sum_{v\in X}w_v(s-d_v)\ge\eta x$. Hence $x\le 8kD$.
So it suffices to show that $E\le 17kx/8$. If $x\ge\eta$, then
$E\le ab\le 1/4=2k\eta\le 2kx$. Suppose now that $x<\eta$.

Let $H=G-X$ and $\rho=(k+1)/(3k+2)$. Since $n=3s-1$ and $a=k-s>0$,
$$
 s-\rho n=\frac{k+1-s}{3k+2}=\frac{1+a}{3k+2}\ge\frac{1}{4k}=2\eta.
$$
For each $v\in V(H)$, we have $d_v\ge s-\eta$. Recall that each
vertex of $G$ has weight $c$. Hence
$$
 c\deg_H(v)=d_v-w(N_G(v)\cap X)\ge s-\eta-x>s-2\eta\ge\rho n.
$$
As $c|V(H)|=n-x$, it follows that $\delta(H)>\rho|V(H)|$.
Let $N=|V(H)|$ and $S=\alpha(G)=s/c$. Then $\alpha(H)\le S$.
Moreover, $c(N-S)=n-x-s=2s-1-x>0$ since $s>k-1\ge 1$ and $x<1$.
Thus $N>S\ge 1$. By Theorem~\ref{thm:degree} and the homogeneity
of $g_k$, we have $c^2e(H)\le c^2g_k(N,S)=g_k(n-x,s)$.

The weight of each edge incident with a vertex of $X$ occurs at
least once in $\sum_{v\in X}w_vd_v$. Thus
$$
 e\le c^2e(H)+\sum_{v\in X}w_vd_v\le g_k(n-x,s)+sx.
$$
By \eqref{eq:g}, we have
$$
 2g_k(n-x,s)-2g_k(n,s)=k(k-1)(x^2-2nx)+2k(3k-4)sx
 =-2kbx+k(k-1)x^2,
$$
where $b=(k-1)n-(3k-4)s$ by \eqref{eq:parameters}.
Since $s-kb=(k-1)a$, we have
$$
 E\le 2(s-kb)x+k(k-1)x^2=2(k-1)ax+k(k-1)x^2\le \frac{17}{8}kx,
$$
where the last inequality follows from $a<1$ and $kx<1/8$.

Consequently, $M-\eps^4\le E\le 17kx/8\le 17k^2D$. It follows that
$$
 ab-M\ge D-\eps^4\ge\frac{M-(1+17k^2)\eps^4}{17k^2}
 \ge\frac{M}{34k^2},
$$
where the last inequality follows from the choice of $\eps$.
\end{proof}

\section{Weights on the disjointness graph}\label{sec:variation}

Let $V=V(G)$. Denote by $\HH$ the family of all independent sets
$I$ of $G$ with $w(I)\ge s-\eps$. Since $\alpha_w(G)=s>\eps$, we have
$\HH\ne\varnothing$ and $\varnothing\notin\HH$.
The \emph{disjointness graph} of $\HH$ has vertex set $\HH$, and
two distinct members $I$ and $J$ are adjacent if and only if
$I\cap J=\varnothing$. For $Z\subseteq V$, let
$\NN(Z)=\{I\in\HH:I\cap Z=\varnothing\}$. In particular, if
$J\in\HH$, then $\NN(J)$ is the neighborhood of $J$ in this graph.

In the construction described in Section~\ref{sec:intro} and used
in Section~\ref{sec:finish}, the new neighbors of $u_J$ are precisely
the vertices $u_I$ with $I\in\NN(J)$. On the other hand,
if an independent set of the resulting graph meets $V$ in $Z$,
then each new vertex in this independent set is of the form $u_I$
with $I\in\NN(Z)$. Thus, in counting edges we need a lower bound
on the weight of $\NN(J)$ for each $J\in\HH$, while in estimating
the independence number we need an upper bound on the weight of
$\NN(Z)$ for each independent set $Z$ of large weight.

Let
\begin{equation}\label{eq:RL}
 R=(k-1)a+M,\qquad L=3R-a=(3k-4)a+3M.
\end{equation}
Since $0<a<1$ and $0<M\le 1/4$, we have $0<R<k$ and $0<L<3k$.
Differentiating $Q$ in \eqref{eq:potential} with respect to $n$
and $s$ and then using $d=1$ and $s-kb=(k-1)a$, we have
\begin{equation}\label{eq:derivatives}
 Q_n=-2kb+2M=2(R-s),\qquad Q_s=-2(3k-4)a-6M=-2L.
\end{equation}

For each nonnegative weight function $\lambda=(\lambda_I)_{I\in\HH}$
on $\HH$, let $\ell_v=\ell_v(\lambda)=\sum_{I\in\HH:\,v\in I}\lambda_I$
for each $v\in V$.
For a real number $x$, let $x_+=\max\{x,0\}$.

\begin{lemma}\label{lem:dual}
There are nonnegative weights $\lambda_I$, $I\in\HH$, with
$\lambda(\HH)=L$ such that
\begin{gather}
 \min_{J\in\HH}\lambda(\NN(J))\ge R-2\eps,
 \label{eq:lower}\\
 \sum_{v\in V}w_v\pos{\ell_v-R}\le\eps.
 \label{eq:incidence}
\end{gather}
\end{lemma}

\begin{proof}
Let $\Lambda$ be the set of all nonnegative weight functions
$\lambda$ on $\HH$ with $\lambda(\HH)=L$. Denote by $K$ the set
of all pairs of vectors $p=(p_J)_{J\in\HH}$ and $h=(h_v)_{v\in V}$
such that $p_J\ge 0$ for each $J\in\HH$, $p(\HH)\le 1$ and
$0\le h_v\le w_v$ for each $v\in V$. For $(p,h)\in K$ and
$\lambda\in\Lambda$, let
$$
 f(p,h;\lambda)=\sum_{J\in\HH}p_J\bigl(R-\eps-\lambda(\NN(J))\bigr)
                  +\sum_{v\in V}h_v(\ell_v-R).
$$
For fixed $\lambda\in\Lambda$, we may maximize the two sums
separately. Thus
$$
 \max_{(p,h)\in K}f(p,h;\lambda)
 =\left(R-\eps-\min_{J\in\HH}\lambda(\NN(J))\right)_+
   +\sum_{v\in V}w_v\pos{\ell_v-R}.
$$
Indeed, choose $J\in\HH$ with $\lambda(\NN(J))$ minimum.
If $\lambda(\NN(J))\ge R-\eps$, take $p=0$. Otherwise, take
$p_J=1$ and $p_I=0$ for all $I\ne J$. In either case, take
$h_v=w_v$ if $\ell_v>R$ and $h_v=0$ otherwise. Since both terms
on the right are nonnegative, it suffices to find a
$\lambda\in\Lambda$ for which the maximum is at most $\eps$.

Fix $(p,h)\in K$. Since $I\in\NN(J)$ if and only if $J\in\NN(I)$
for $I,J\in\HH$, we have
$$
 \sum_{J\in\HH}p_J\lambda(\NN(J))=\sum_{I\in\HH}\lambda_Ip(\NN(I)),
 \qquad \sum_{v\in V}h_v\ell_v=\sum_{I\in\HH}\lambda_Ih(I).
$$
Thus
$$
 f(p,h;\lambda)=(R-\eps)p(\HH)-Rh(V)
                  -\sum_{I\in\HH}\lambda_I\bigl(p(\NN(I))-h(I)\bigr).
$$
Let $q=\max_{I\in\HH}\{p(\NN(I))-h(I)\}$. Since $0\le h(I)\le w(I)\le s$
and $0\le p(\NN(I))\le 1$ for each $I\in\HH$, we have $-s\le q\le 1$.
Since $\lambda(\HH)=L$, the last sum is at most $Lq$.
Equality holds if we assign weight $L$ to a member of $\HH$
attaining the maximum in the definition of $q$ and weight zero
to all the other members. Hence
$$
 \min_{\lambda\in\Lambda}f(p,h;\lambda)=(R-\eps)p(\HH)-Rh(V)-Lq.
$$
We claim that
\begin{equation}\label{eq:variation}
 (R-\eps)p(\HH)-Rh(V)-Lq\le\eps.
\end{equation}

Let $\tau=\eps^2$. For each $v\in V$, replace $w_v$ by
$w'_v=w_v-\tau h_v$. For each $J\in\HH$, add a vertex $u_J$ of
weight $w'_{u_J}=\tau p_J$ and join $u_J$ to all the vertices of $J$.
Let $G'$ be the resulting graph. Note that no two new vertices are
adjacent in $G'$. Since each $J\in\HH$ is independent in $G$, $G'$
is triangle-free. Moreover, $w'_v\ge(1-\tau)w_v\ge 0$ for each
$v\in V$. Denote by $n'$ and $e'$ the total vertex weight and the
total edge weight of $G'$, respectively. Let $u=p(\HH)-h(V)$ and
$s'=s+\tau q$. Then $n'=n+\tau u$.

Let $I'$ be an independent set of $G'$ and let $I=I'\cap V$.
If $u_J\in I'$, then $I\cap J=\varnothing$. So, if $I\in\HH$, then
$$
 w'(I')\le w(I)-\tau h(I)+\tau p(\NN(I))\le s+\tau q=s'.
$$
Suppose that $I\notin\HH$. Since $\tau(1+s)\le\eps$, $p(\HH)\le 1$
and $q\ge-s$, we have
$$
 w'(I')\le w(I)+\tau p(\HH)<s-\eps+\tau\le s-\tau s\le s'.
$$
Hence $\alpha_{w'}(G')\le s'$. Note that $|u|\le 3k$ and $|q|\le k$
as $h(V)\le n<3k$ and $-s\le q\le 1$. Thus
$3s'-n'=1+\tau(3q-u)\ge 1-6k\tau>0$. So $(G',w',s')$ is admissible.

For each edge $vz$ of $G$, we have
$w'_vw'_z\ge w_vw_z-\tau(h_vw_z+h_zw_v)$. It follows that
$$
 \sum_{vz\in E(G)}w'_vw'_z\ge e-\tau\sum_{v\in V}h_vd_v
 \ge e-\tau s h(V).
$$
For each $J\in\HH$, the edges incident with $u_J$ have total weight
$\tau p_Jw'(J)$, where $w'(J)=w(J)-\tau h(J)\ge s-\eps-\tau s$.
Since $p(\HH)\le 1$, we have
$$
 e'-e\ge-\tau s h(V)+\tau(s-\eps-\tau s)p(\HH)
 \ge\tau\bigl(su-\eps p(\HH)\bigr)-\tau^2s.
$$

Since $Q$ is a quadratic form, by \eqref{eq:derivatives},
$$
 Q(n',s')-Q(n,s)=\tau(Q_nu+Q_sq)+\tau^2Q(u,q)
 =2\tau\bigl((R-s)u-Lq\bigr)+\tau^2Q(u,q).
$$
By the choice of $(G,w,s)$ in \eqref{eq:base} and the admissibility
of $(G',w',s')$, we have
$$
 \begin{aligned}
 \tau^2=\eps^4&\ge\PP(G',w',s')-\PP(G,w,s)=2(e'-e)+Q(n',s')-Q(n,s)\\
 &\ge 2\tau\bigl(Ru-\eps p(\HH)-Lq\bigr)+\tau^2\bigl(Q(u,q)-2s\bigr).
 \end{aligned}
$$
Substituting $u=p(\HH)-h(V)$, we obtain
$$
 (R-\eps)p(\HH)-Rh(V)-Lq\le\frac{\tau}{2}\bigl(1+2s-Q(u,q)\bigr).
$$

Let $d_0=3q-u$. By \eqref{eq:parameters} and \eqref{eq:potential},
$$
 Q(u,q)=-uq+(kd_0-q)\bigl(q-(k-1)d_0\bigr)-Md_0^2.
$$
As $|u|\le 3k$ and $|q|\le k$, we have $|d_0|\le 6k$,
$|kd_0-q|\le 7k^2$ and $|q-(k-1)d_0|\le 7k^2$. Since $M\le 1/4$
and $k\ge 2$, $|Q(u,q)|\le 3k^2+49k^4+9k^2\le 52k^4$. Hence
$$
 \frac{\tau}{2}\bigl(1+2s-Q(u,q)\bigr)
 \le\frac{\eps^2}{2}(1+2k+52k^4)\le 27k^4\eps^2\le\eps
$$
by the choice of $\eps$. Thus \eqref{eq:variation} holds for every
$(p,h)\in K$.

Note that $K$ and $\Lambda$ are nonempty compact convex polytopes.
Consider the finite game on their vertex sets with payoff $f$.
Since $f$ is affine in $(p,h)$ and $\lambda$ separately, independent
mixed strategies with means $(p,h)$ and $\lambda$ have expected
payoff $f(p,h;\lambda)$. These means range over $K$ and $\Lambda$,
respectively, since each polytope is the convex hull of its vertices.
By von Neumann's minimax theorem~\cite{vonN} and \eqref{eq:variation},
we have
$$
 \min_{\lambda\in\Lambda}\max_{(p,h)\in K}f(p,h;\lambda)
 =\max_{(p,h)\in K}\min_{\lambda\in\Lambda}f(p,h;\lambda)\le\eps.
$$
Take $\lambda\in\Lambda$ attaining the minimum on the left.
Then $R-\eps-\min_{J\in\HH}\lambda(\NN(J))\le\eps$ and
$\sum_{v\in V}w_v\pos{\ell_v-R}\le\eps$. Thus the same $\lambda$
satisfies both \eqref{eq:lower} and \eqref{eq:incidence}.
\end{proof}

In the following, let $\lambda$ be as in Lemma~\ref{lem:dual}.
The following lemma is a consequence of \eqref{eq:incidence}
and a matching lemma of \LPR.

\begin{lemma}\label{lem:upper}
Let $Z$ be an independent set of $G$. If $w(Z)\ge s-1/2$, then
$\lambda(\NN(Z))\le R+6k\eps$.
\end{lemma}

\begin{proof}
We may assume that $\NN(Z)\ne\varnothing$. Let $H=G-Z$ and let
$B$ be a maximum independent set of $H$. Each member of $\NN(Z)$
is an independent set of $H$ of weight at least $s-\eps$. Since
all the vertices of $G$ have the same weight $c$, we have
$s-\eps\le w(B)=c\alpha(H)\le c\alpha(G)=s$.

Let $F$ be a maximum matching between $B$ and $V(H)\setminus B$
in $H$. Let $W$ consist of the vertices of $B$ not saturated by
$F$. Since
$|F|\le |V(H)|-|B|$, we have
$|W|=|B|-|F|\ge 2|B|-|V(H)|$. Recall that $n=3s-1$. Thus
$$
 w(W)\ge 2w(B)+w(Z)-n\ge 2(s-\eps)+(s-1/2)-(3s-1)=1/2-2\eps.
$$

Let $H'$ be the graph obtained from $H$ by deleting all the edges
incident with vertices of $W$. Since $B$ is a maximum
independent set of $H$ and $F$ is a maximum matching between $B$
and $V(H)\setminus B$, it follows from~\cite[Lemma~2.2]{density}
that $\alpha(H')=\alpha(H)$. Let $I\in\NN(Z)$. Since each vertex
of $W$ is isolated in $H'$, $I\cup W$ is an independent set of $H'$. So
$$
 w(W\setminus I)=w(I\cup W)-w(I)\le c\alpha(H')-w(I)
 \le s-(s-\eps)=\eps.
$$
Hence $w(I\cap W)\ge w(W)-\eps$ for each $I\in\NN(Z)$.

The set $W$ is independent of the choice of $I$. Multiplying by
$\lambda_I$ and summing over $I\in\NN(Z)$, we obtain by
\eqref{eq:incidence}
$$
 \begin{aligned}
 (w(W)-\eps)\lambda(\NN(Z))
 &\le\sum_{I\in\NN(Z)}\lambda_Iw(I\cap W)
 =\sum_{v\in W}w_v\sum_{\substack{I\in\NN(Z)\\v\in I}}\lambda_I\\
 &\le\sum_{v\in W}w_v\ell_v
 \le Rw(W)+\sum_{v\in V}w_v\pos{\ell_v-R}\le Rw(W)+\eps.
 \end{aligned}
$$
Since $\eps\le 1/(12k)$, we have $w(W)-\eps\ge 1/2-3\eps\ge 1/4$.
It follows that
$$
 \lambda(\NN(Z))\le R+\frac{(R+1)\eps}{w(W)-\eps}
 \le R+4(k+1)\eps\le R+6k\eps,
$$
where the last two inequalities follow from $R<k$ and $k\ge 2$,
respectively.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:finish}

By the construction in Section~\ref{sec:intro}, it suffices to
prove the upper bound. Recall that $M>0$ by our assumption.
We retain the weights $\lambda_I$ chosen in Lemma~\ref{lem:dual}
and put $t=1/(12k)$.

We now return to the graph $G$ of Lemma~\ref{lem:base} and retain
the weight of each vertex of $G$. For each $J\in\HH$, we add a
vertex $u_J$ of weight $t\lambda_J$ to $G$ and join $u_J$ to each
vertex of $J$. This time we join two distinct new vertices $u_I$
and $u_J$ if and only if $I\cap J=\varnothing$. Denote the resulting graph by $G^+$ and
the weight function on $V(G^+)$ by $w^+$. Denote by $n^+$ and $e^+$
the total vertex weight and the total edge weight of $G^+$, respectively. Since
$\lambda(\HH)=L$, we have $n^+=n+tL$.

We claim that $G^+$ is triangle-free. Suppose not. Since $G$ is
triangle-free and $J$ is independent in $G$ for each $J\in\HH$,
any triangle of $G^+$ contains at least two new vertices, say
$u_I$ and $u_J$. As $I\cap J=\varnothing$, $u_I$ and $u_J$ have
no common neighbor in $V(G)$. So the third vertex is also a new
vertex, say $u_T$ with $T\in\HH$. Then $I,J$ and $T$ are pairwise
disjoint. Using a weighted version of the observation
preceding~\cite[Fact~3.1]{next} and noting that $\eps<1/3$, we have
$$
 n\ge w(I\cup J\cup T)=w(I)+w(J)+w(T)\ge 3(s-\eps)>3s-1=n,
$$
a contradiction.

Let $s^+=s+tR+\eps/2$. We next show that $\alpha_{w^+}(G^+)\le s^+$.
Let $I^+$ be an independent set of $G^+$ and let $Z=I^+\cap V(G)$.
As $L<3k$, the total weight of the new vertices is $tL<1/4$.
If $w(Z)<s-1/2$, then $w^+(I^+)\le w(Z)+tL<s-1/4<s^+$.
Suppose now that $w(Z)\ge s-1/2$. For each $u_J\in I^+$, we have
$J\cap Z=\varnothing$, that is, $J\in\NN(Z)$. By Lemma~\ref{lem:upper},
$$
 w^+(I^+)\le w(Z)+t\lambda(\NN(Z))\le s+t(R+6k\eps)
 =s+tR+\eps/2=s^+.
$$
Thus $\alpha_{w^+}(G^+)\le s^+$. By \eqref{eq:RL},
$3s^+-n^+=1+t(3R-L)+3\eps/2=1+ta+3\eps/2>0$.
So $(G^+,w^+,s^+)$ is admissible and
$\PP^+=\PP(G^+,w^+,s^+)\le 0$ by \eqref{eq:M} and \eqref{eq:potential}.

For each $J\in\HH$, the neighbors of $u_J$ in $V(G)$ and in
$V(G^+)\setminus V(G)$ have total weights $w(J)$ and
$t\lambda(\NN(J))$, respectively. For each edge $u_Iu_J$ joining
two new vertices, its weight $t^2\lambda_I\lambda_J$ occurs twice
in the sum
$t^2\sum_{J\in\HH}\lambda_J\lambda(\NN(J))$, once for $I$ and
once for $J$. Thus
$$
 2e^+=2e+2t\sum_{J\in\HH}\lambda_Jw(J)
            +t^2\sum_{J\in\HH}\lambda_J\lambda(\NN(J)).
$$
By the definition of $\HH$ and \eqref{eq:lower}, we have
$$
 2e^+\ge 2e+2t(s-\eps)L+t^2L(R-2\eps)
       =2e+2tsL+t^2LR-2tL(1+t)\eps.
$$
Since $tL<1/4$ and $t<1$, it follows that
\begin{equation}\label{eq:edges}
 2e^+\ge 2e+2tsL+t^2LR-\eps.
\end{equation}

To estimate $Q(n^+,s^+)$, we first evaluate $Q(n^+,s_*)$, where
$s_*=s+tR$. Since $n^+=n+tL$ and $Q$ is a quadratic form,
by \eqref{eq:derivatives}, we have
$$
 Q(n^+,s_*)-Q(n,s)=t\bigl(Q_nL+Q_sR\bigr)+t^2Q(L,R)
                  =-2tsL+t^2Q(L,R).
$$
By \eqref{eq:RL}, $3R-L=a$, $k(3R-L)-R=ka-R=a-M$ and
$R-(k-1)(3R-L)=M$. Substituting $L$ and $R$ for $n$ and $s$,
respectively, in \eqref{eq:parameters} and \eqref{eq:potential},
and noting that $a+b=1$, we obtain
$$
 LR+Q(L,R)=(a-M)M-Ma^2=M\bigl(a(1-a)-M\bigr)=M(ab-M).
$$
Consequently,
\begin{equation}\label{eq:gain}
 2tsL+t^2LR+Q(n^+,s_*)-Q(n,s)=t^2\bigl(LR+Q(L,R)\bigr)=t^2M(ab-M).
\end{equation}
The term $t^2LR$ in \eqref{eq:edges} comes from the edges joining
pairs of new vertices. It cancels the term $-t^2LR$ in $t^2Q(L,R)$.

It remains to estimate $Q(n^+,s^+)-Q(n^+,s_*)$.
For $s_*\le y\le s^+$, let $z=y-s_*$, $d_y=3y-n^+$ and $a_y=kd_y-y$.
Then $0\le z\le\eps/2\le 1/(24k)$. Since $3s-n=1$, $k-s=a$,
$3R-L=a$ and $ka-R=a-M$, we have
$$
 d_y=1+ta+3z,\qquad a_y=a+t(a-M)+(3k-1)z.
$$
As $a<1$ and $M>0$, we have $d_y<1+1/(12k)+1/(8k)<2$ and
$a_y<1+1/(12k)+1/8<2$. By \eqref{eq:g} and \eqref{eq:potential},
$$
 Q_s(n^+,y)=-2(3k-4)a_y-6Md_y\ge -4(3k-4)-12M\ge -12k.
$$
By the mean value theorem, for some $\xi\in(s_*,s^+)$, we have
$$
 Q(n^+,s^+)-Q(n^+,s_*)=Q_s(n^+,\xi)(s^+-s_*)\ge -6k\eps.
$$

By \eqref{eq:edges} and \eqref{eq:gain}, it follows that
$$
 \begin{aligned}
 \PP^+=2e^++Q(n^+,s^+)&\ge 2e+2tsL+t^2LR+Q(n^+,s_*)-(1+6k)\eps\\
 &=\PP(G,w,s)+t^2M(ab-M)-(1+6k)\eps.
 \end{aligned}
$$
By \eqref{eq:base} and Lemma~\ref{lem:gap}, we have
$$
 \PP^+\ge-\eps^4+\frac{t^2M^2}{34k^2}-(1+6k)\eps
 \ge\frac{M^2}{4896k^4}-7k\eps,
$$
where the last inequality follows from $t=1/(12k)$ and
$\eps^4+\eps\le k\eps$. Since $\eps<M^2/(34272k^5)$, we have
$\PP^+>0$, a contradiction.
This completes the proof of Theorem~\ref{thm:main} and hence
of Conjecture~\ref{conj:and}.\hfill$\square$

\newpage
\section*{Acknowledgements}

This work was supported by the National Natural Science Foundation of China
(Nos.~12371348 and 12201258) and the High-Quality Science and Technology
Cultivation Project of Jiangsu Normal University (No.~\mbox{JSNUGZL2026069}).

\section*{Declaration of competing interest}

The authors declare that they have no known competing financial
interests or personal relationships that could have appeared to
influence the work reported in this paper.

\section*{Data availability}

No data were used for the research described in this article.

\section*{Declaration of generative AI and AI-assisted technologies}

Building on the work of \LPR, the authors proposed combining
perturbations of vertex weights with the minimax theorem.
With assistance from ChatGPT (OpenAI), the authors
further developed this idea into a proof of \Andrasfai's \RT\
conjecture.
ChatGPT was
also used to assist in checking proofs and polishing the exposition of this paper.
The authors reviewed the AI-assisted material and take full responsibility for the correctness, originality and
content of this manuscript.

\end{document}